\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Invariant elements near almost invariant families in modular lattices},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathcal F}
\newcommand{\LL}{\mathcal L}
\newcommand{\E}{\mathbb E}
\newcommand{\Cinv}{C_{\mathrm{inv}}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\meet}{\wedge}
\newcommand{\join}{\vee}

\begin{document}
\title[Invariant elements near almost invariant families]{Invariant elements near almost invariant families in modular lattices}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 27, 2026}
\thanks{\textbf{AI disclosure.} OpenAI Codex and Anthropic's Claude generated the mathematical arguments, proofs and \LaTeX{} source under the contributor's supervision.
Codex worked on the single-orbit theorem and earlier bounds.
Claude developed the Boolean optimization problem, derived the bound $14/5$, found the data in Table \ref{tab:lower} and drafted the paper.
Codex checked and revised the proofs and adapted Ryan's construction to include the two-element field.
Both systems checked the literature.
The proofs have not been independently refereed.}

\begin{abstract}
    In a modular lattice put $d(a,b)=\ell[a\wedge b,a]$ and $\delta(a,b)=d(a,b)+d(b,a)$, where $\ell$ denotes interval length.
    Let $\mathcal F$ be a nonempty family with $d(a,b)\le r$ for all $a,b\in\mathcal F$, where $r$ is a positive integer.
    Polishchuk and Ryan asked for the least universal constant $C_{\mathrm{inv}}$ such that some element $w$ fixed by every automorphism preserving $\mathcal F$ satisfies $\delta(a,w)\le C_{\mathrm{inv}}r$ for all $a\in\mathcal F$.
    We narrow their interval $2+2/17475\le C_{\mathrm{inv}}\le3$ to $2.32<C_{\mathrm{inv}}\le14/5$.
    The upper bound compares the farthest members of the family at different points of a chain of fixed elements.
    The lower bound holds already for finite groups acting on finite-dimensional vector spaces over any division ring.
    We characterize the optimal constant for finite Boolean lattices as a supremum over finite matrices of densities and vectors of weights.
    For a single orbit we obtain $2r-1$ without assuming that the orbit is finite or that the lattice has finite rank.
    This bound is sharp for infinitely many $r$ and applies in particular to almost invariant subspaces in arbitrary dimension.
\end{abstract}

\maketitle

\section{Introduction}

Let $L$ be a modular lattice.
For $x\le y$ let $\ell[x,y]$ be the length of the interval $[x,y]$, and for arbitrary $x,y\in L$ put
$$
    d(x,y)=\ell[x\meet y,x],\qquad \delta(x,y)=d(x,y)+d(y,x).
$$
In the lattice of subspaces of a vector space, $d(X,Y)=\dim X/(X\cap Y)$.
In a power set lattice, $d(X,Y)=|X\setminus Y|$ and $\delta(X,Y)=|X\mathbin{\triangle}Y|$, with all infinite values read as $\infty$.

Let $r\ge1$ be an integer and let $\F\subset L$ be a nonempty family with
\begin{equation}\label{eq:hyp}
    d(a,b)\le r\qquad\text{for all }a,b\in\F .
\end{equation}
Let $H$ be the group of all automorphisms of $L$ which map $\F$ onto itself.
We ask how close to all members of $\F$ an $H$-fixed element can be.
Questions of this kind go back to work on subgroups close to normal subgroups \cite{BeLe1989}, on sets that are almost invariant under a permutation group \cite{BrPaPr1995,Ne1996}, and on general almost invariant families \cite{Wa1998}.
For a single orbit of sets Neumann obtained the sharp bound $2r-1$ for the symmetric difference, as recalled in \cite[Section 1]{PoRy2026}.
Kazhdan and Polishchuk \cite{KaPo2023} gave explicit bounds for subspaces and conjectured polynomial ones.
Polishchuk and Ryan \cite{PoRy2026} proved this conjecture for modular lattices, even when the fixed element is required to be a finite join of finite meets of members of the family.
For arbitrary fixed elements they obtained the following linear bounds on the total distance $\delta$.

\begin{itemize}
    \item If $\F$ is one orbit of a group, and either the orbit is finite or $L$ has finite rank, then there is a fixed element $w$ with $\delta(a,w)\le2r-1$ for $a\in\F$ \cite[Theorems 3.1 and 4.3]{PoRy2026}.
    For infinitely many $r$ this cannot be improved \cite[Proposition 3.4]{PoRy2026}.
    \item For every $\F$ with \eqref{eq:hyp} there is an $H$-fixed $w$ with $\delta(a,w)\le3r$ for $a\in\F$ \cite[Theorem 5.6]{PoRy2026}.
\end{itemize}

Let $\Cinv$ be the infimum of the numbers $C$ such that every family with \eqref{eq:hyp}, for every $r$ and $L$, admits an $H$-fixed $w$ with $\delta(a,w)\le Cr$ for all $a\in\F$.
Polishchuk and Ryan proved $2+2/17475\le\Cinv\le3$ and left the exact value open \cite[Section 1 and Theorems 5.6 and 6.4]{PoRy2026}.
We improve both bounds and remove the finiteness assumptions for one orbit.

\begin{theorem}\label{thm:upper}
    Let $\F$ be a family with \eqref{eq:hyp} in a modular lattice.
    There is an $H$-fixed element $w$ such that
    $$
        \delta(a,w)\le\left\lfloor\frac{14r}{5}\right\rfloor\qquad\text{for all }a\in\F .
    $$
\end{theorem}

No finiteness of $\F$, $H$ or $L$ is assumed, and $\F$ may consist of any number of orbits.
For $r=1$ the bound is $2$.

\begin{theorem}\label{thm:lower}
    We have $\Cinv>2.32$.
    More precisely, for every division ring $D$ and arbitrarily large integers $r$ there are a finite-dimensional vector space $V$ over $D$, a finite group $G$ of linear automorphisms of $V$ and a $G$-invariant family of subspaces satisfying \eqref{eq:hyp} such that every $G$-invariant subspace $W$ satisfies $\delta(A,W)>2.32\,r$ for some member $A$.
\end{theorem}

Ryan reports a computational example with ratio at least $41164/20368\approx2.021$ \cite[REMARKS.md, B3(b), Example 2]{Ryan2026AlmostInvariant}.

\begin{theorem}\label{thm:orbit}
    Let a group $G$ act by automorphisms on a modular lattice $L$, and let $a\in L$ satisfy $d(a,ga)\le r$ for all $g\in G$, where $r\ge1$.
    Then there is a $G$-fixed element $w$ with $\delta(a,w)\le2r-1$.
\end{theorem}

For subspaces this gives the following statement, which was known if the orbit is finite or $\dim V<\infty$.

\begin{corollary}\label{cor:subspaces}
    Let a group $G$ act by linear or semilinear automorphisms on a vector space $V$ of arbitrary dimension over a division ring, and let $A\subset V$ be a subspace with $\dim A/(A\cap gA)\le r$ for all $g\in G$, where $r\ge1$.
    Then there is a $G$-invariant subspace $W$ with
    $$
        \dim A/(A\cap W)+\dim W/(A\cap W)\le 2r-1 .
    $$
\end{corollary}

The families in Theorem \ref{thm:lower} consist of coordinate subspaces, so they live in finite Boolean lattices.
The next result describes exactly what can be achieved there.
Let $m_1,\dots,m_b>0$ and let $P=(p_{ki})$ be a $K\times b$ matrix with entries in $[0,1]$.
For $1\le k,l\le K$ and $J\subset\{1,\dots,b\}$ put
\begin{equation}\label{eq:program}
    \begin{gathered}
        D(k,l)=\sum_{i=1}^b m_i\,p_{ki}(1-p_{li}),\\
        \cost(k,J)=\sum_{i\notin J}m_ip_{ki}+\sum_{i\in J}m_i(1-p_{ki}).
    \end{gathered}
\end{equation}
If $\max_{k,l}D(k,l)>0$, let
$$
    \val(m,P)=\frac{\min_J\max_k\cost(k,J)}{\max_{k,l}D(k,l)},
$$
and let $\beta$ be the supremum of $\val(m,P)$ over all $K,b,m,P$.

\begin{theorem}\label{thm:boolean}
    For a finite set $\Omega$ and a nonempty family $\F$ of subsets of $\Omega$ let $H$ be the group of permutations of $\Omega$ preserving $\F$, and put $r(\F)=\max_{a,b\in\F}|a\setminus b|$.
    Then
    $$
        \sup_{\F}\ \min_{w}\ \max_{a\in\F}\frac{|a\mathbin{\triangle}w|}{r(\F)}=\beta ,
    $$
    where the supremum is over all $\Omega$ and $\F$ with $r(\F)>0$, and the minimum is over $H$-invariant sets $w$.
    Moreover,
    $$
        2.32<\frac{34705475}{14958299}\le\beta\le\Cinv\le14/5.
    $$
\end{theorem}

\subsection*{Method}
We use the chain of $H$-fixed near-minimizers constructed by Polishchuk and Ryan for a common probability measure on $\F$ at different levels.
For Theorem \ref{thm:orbit} we retain two boundary terms and estimate their expectations by exchanging two independent random members of $\F$.
For Theorem \ref{thm:upper} we compare the farthest members of $\F$ at pairs of points in the middle of the chain.
For nearby indices we charge the distance between the chain points.
The triangle inequality at the two ends of the chain offsets the total cost of these pairs.
In Section \ref{sec:limit} we show that the numerical inequalities used to select a point of the chain cannot give a constant below $25/9$.

For linear actions over fields, the preprint contributed by Hu \cite[Theorem 1]{Hu2026} improves the bounds $d(w,a)\le r$, $d(a,w)\le r(r+1)$ of \cite[Theorem 5.2]{PoRy2026} to $d(w,a)\le r$, $d(a,w)\le r^2$.
The extra constraint $d(w,a)\le r$ can force a quadratic loss in the other direction \cite[Theorem 6.1]{PoRy2026}.
Theorem \ref{thm:upper} controls the sum and imposes no such constraint.

\section{An invariant chain}\label{sec:chain}

Fix $\F$ with \eqref{eq:hyp}.
Let $\LL$ be the set of elements $x\in L$ with $\delta(x,a)<\infty$ for some, equivalently for all, $a\in\F$.
It is a sublattice, it is preserved by $H$, any finite subset of $\LL$ lies in an interval of finite length, and $d$ satisfies the triangle inequality on $\LL$ \cite[Lemma 2.1]{PoRy2026}.
We write $\LL^H$ for the set of $H$-fixed elements of $\LL$.
We use the following result.

\begin{lemma}[{\cite[Lemma 5.1]{PoRy2026}}]\label{lem:PR}
    Let $I_1,\dots,I_n\subset(0,1)$ be disjoint closed intervals of positive length in increasing order, and let $\tau>0$.
    There are a finitely supported probability measure $\mu$ on $\F$, levels $t_j\in I_j$, and elements $s_1\ge s_2\ge\dots\ge s_n$ of $\LL^H$ such that for $1\le j\le n$ and all $s\in\LL$
    $$
        f_{t_j}(s_j)\le f_{t_j}(s)+\tau,\qquad\text{where}\quad
        f_t(s)=\E_{b\sim\mu}\bigl[(1-t)\,d(b,s)+t\,d(s,b)\bigr].
    $$
\end{lemma}

In particular $\LL^H\ne\varnothing$.
The measure $\mu$ need not be $H$-invariant.
If $u\le s_j\le v$ are elements of $\LL$, then comparing $s_j$ with $v$ and with $u$ gives \cite[(5.3)--(5.4)]{PoRy2026}
\begin{align}
    \E_{b\sim\mu}\,\ell[b\meet s_j,b\meet v]&\le t_j\,\ell[s_j,v]+\tau,\label{eq:up}\\
    \E_{b\sim\mu}\,d(b\meet s_j,u)&\ge t_j\,\ell[u,s_j]-\tau.\label{eq:down}
\end{align}

Let $n\ge3$ and apply Lemma \ref{lem:PR} with $\tau=n^{-3}$ and with the intervals of radius $1/(n(n+1))$ centered at $j/(n+1)$.
For
$$
    c=\frac{1-1/n}{n+1}
$$
this gives $t_j\ge cj$ and $1-t_j\ge c(n+1-j)$ for $1\le j\le n$.
For $a\in\F$ put
$$
    x_j(a)=d(a,s_j),\qquad y_j(a)=d(s_j,a).
$$
Since the chain decreases, $x_j(a)$ is nondecreasing and $y_j(a)$ is nonincreasing in $j$.
The next lemma refines \cite[(5.11)]{PoRy2026}.
The proof follows \cite[Section 5.4]{PoRy2026}, except that we keep the terms $Q_0$ and $P_n$.

\begin{lemma}\label{lem:average}
    For $a,b\in\F$ let
    $$
        P_n(a,b)=d(a\meet s_n,b\meet s_n),\qquad Q_0(a,b)=d(b\join s_1,a\join s_1).
    $$
    Then for every $a\in\F$
    \begin{align}
        c\sum_{j=1}^n x_j(a)+\E_{b\sim\mu}P_n(a,b)&\le r+n\tau,\label{eq:avx}\\
        c\sum_{j=1}^n y_j(a)+\E_{b\sim\mu}Q_0(a,b)&\le r+n\tau.\label{eq:avy}
    \end{align}
    Moreover,
    \begin{equation}\label{eq:boundary}
        \E_{b\sim\mu}P_n(b,a)\ge t_n\,y_n(a)-\tau,\qquad
        \E_{b\sim\mu}Q_0(b,a)\ge(1-t_1)\,x_1(a)-\tau .
    \end{equation}
\end{lemma}

\begin{proof}
    Fix $a$ and let $b\in\F$.
    Put $s_0=s_1\join a\join b$, $s_{n+1}=s_n\meet a\meet b$ and, for $0\le i\le n$,
    $$
        a_i=(a\meet s_i)\join s_{i+1},\qquad b_i=(b\meet s_i)\join s_{i+1},\qquad
        P_i=d(a_i,b_i),\quad Q_i=d(b_i,a_i).
    $$
    Here $a_0=a\join s_1$ and $a_n=a\meet s_n$, so the notation agrees with the statement.
    None of $a_0,\dots,a_n$ depends on $b$.

    By modularity $\ell[s_{i+1},a_i]=\ell[a\meet s_{i+1},a\meet s_i]$, and the same holds with $a$ replaced by $a\meet b$.
    Since $((a\meet b)\meet s_i)\join s_{i+1}\le a_i\meet b_i$, we get
    $$
        P_i\le\ell[a\meet s_{i+1},a\meet s_i]-\ell[a\meet b\meet s_{i+1},a\meet b\meet s_i].
    $$
    Because $a\meet s_0=a$ and $a\meet s_{n+1}=a\meet b\meet s_{n+1}=s_{n+1}$, summation over $i$ gives
    \begin{equation}\label{eq:layers}
        \sum_{i=0}^nP_i\le d(a,b)\le r,\qquad \sum_{i=0}^nQ_i\le d(b,a)\le r,
    \end{equation}
    where the second inequality follows by exchanging $a$ and $b$.
    This argument for \eqref{eq:layers} works for any finite decreasing chain in $\LL$, including a chain of just two elements.

    Let $0\le i<n$.
    Then $a_i\ge s_{i+1}$ and, by modularity, $a_i\meet b_i=(b\meet a_i)\join s_{i+1}$.
    Hence $\ell[s_{i+1},a_i\meet b_i]=\ell[b\meet s_{i+1},b\meet a_i]$, and \eqref{eq:up} for $s_{i+1}\le a_i$ gives
    $$
        \E_bP_i\ge(1-t_{i+1})\,\ell[s_{i+1},a_i]-\tau .
    $$
    Let $1\le i\le n$.
    Then $a_i\le s_i$ and $b_i\join a_i=(b\meet s_i)\join a_i$, so $Q_i=d(b\meet s_i,a_i)$, and \eqref{eq:down} gives
    $$
        \E_bQ_i\ge t_i\,\ell[a_i,s_i]-\tau .
    $$
    We have $\ell[s_1,a_0]=x_1(a)$, $\ell[s_{i+1},a_i]=x_{i+1}(a)-x_i(a)$ for $1\le i<n$, $\ell[a_i,s_i]=y_i(a)-y_{i+1}(a)$ for $1\le i<n$ and $\ell[a_n,s_n]=y_n(a)$.
    Therefore
    $$
        \sum_{i=0}^{n-1}(n-i)\,\ell[s_{i+1},a_i]=\sum_{j=1}^nx_j(a),\qquad
        \sum_{i=1}^{n}i\,\ell[a_i,s_i]=\sum_{j=1}^ny_j(a).
    $$
    Since $1-t_{i+1}\ge c(n-i)$ and $t_i\ge ci$, taking expectations in \eqref{eq:layers} yields \eqref{eq:avx} and \eqref{eq:avy}.
    Finally, $P_n(b,a)=Q_n$ and $Q_0(b,a)=P_0$, and \eqref{eq:boundary} is the case $i=n$ of the second estimate together with the case $i=0$ of the first.
\end{proof}

\section{One orbit}

\begin{proposition}\label{prop:orbit}
    Suppose that $H$ acts transitively on $\F$, and let $a\in\F$.
    Put
    $$
        h_+=\min_{z\in\LL^H}d(a,z),\qquad h_-=\min_{z\in\LL^H}d(z,a).
    $$
    Then there is $w\in\LL^H$ with $\delta(b,w)\le2r-\max(1,h_++h_-)$ for all $b\in\F$.
\end{proposition}

\begin{proof}
    We use the notation of Section \ref{sec:chain}.
    Since the $s_j$ are fixed by $H$ and $H$ is transitive, the numbers $x_j=x_j(a)$ and $y_j=y_j(a)$ do not depend on $a\in\F$.
    Let $a$ and $b$ be independent with law $\mu$.
    Exchanging them and using \eqref{eq:boundary} we get
    $$
        \begin{aligned}
            \E\bigl[P_n(a,b)+Q_0(a,b)\bigr]&=\E\bigl[P_n(b,a)+Q_0(b,a)\bigr]\\
            &\ge cn\,(x_1+y_n)-2\tau\ge cn\,(h_++h_-)-2\tau .
        \end{aligned}
    $$
    We add \eqref{eq:avx} and \eqref{eq:avy} and take the expectation over $a$.
    Let $R$ be the average of $\delta(a,s_j)$ over $1\le j\le n$, which does not depend on $a$.
    We obtain
    $$
        cn\,(R+h_++h_-)\le2r+2(n+1)\tau .
    $$
    Thus $\min_{z\in\LL^H}\delta(a,z)\le R$ for every $n$.
    As $n\to\infty$ we have $cn\to1$ and $n\tau\to0$.
    The minimum is independent of $n$ and is attained since the distances are nonnegative integers.
    Hence some $w\in\LL^H$ satisfies $\delta(a,w)\le2r-h_+-h_-$, and by transitivity the same holds for all members of $\F$.
    This proves the claim if $h_++h_-\ge1$.

    Suppose that $h_+=h_-=0$.
    Then there are $p,q\in\LL^H$ with $p\le a\le q$, and by transitivity $\F\subset[p,q]$.
    The interval $[p,q]$ has finite length and is preserved by $H$.
    We apply \cite[Theorem 4.3]{PoRy2026} to the action of $H$ on the finite rank lattice $[p,q]$.
    It gives an $H$-fixed element $w\in[p,q]$ with $\delta(a,w)\le2r-1$.
\end{proof}

The elements realizing $h_+$ and $h_-$ may be different.
This is why the last case needs a separate argument.
Theorem 4.3 of \cite{PoRy2026} rests on the $\mathrm{CAT}(0)$ geometry of the orthoscheme complex of a modular lattice of finite rank \cite{ChChHiOs2020}.

\begin{proof}[Proof of Theorem \ref{thm:orbit} and Corollary \ref{cor:subspaces}]
    Let $\F=\{ga:g\in G\}$.
    Then \eqref{eq:hyp} holds, because $d(ga,ha)=d(a,g^{-1}ha)$.
    Every $g\in G$ induces an element of $H$, so $H$ is transitive on $\F$ and $H$-fixed elements are $G$-fixed.
    Proposition \ref{prop:orbit} gives the theorem.
    The corollary is the case of the lattice of subspaces of $V$, on which linear and semilinear automorphisms act by lattice automorphisms.
\end{proof}

\section{Arbitrary families}\label{sec:upper}

We keep the notation of Section \ref{sec:chain}.
For $1\le i\le n$ choose $a_i\in\F$ maximizing $\delta(a,s_i)$ over $a\in\F$.
The maximum exists, since these are integers bounded by $\delta(a_*,s_i)+2r$ for any fixed $a_*\in\F$.
Put
$$
    c_{ij}=\delta(a_i,s_j),\qquad \lambda_{ij}=\delta(s_i,s_j),\qquad M=\min_{w\in\LL^H}\sup_{a\in\F}\delta(a,w).
$$
Then $c_{ii}\ge M$ for all $i$.

\begin{lemma}\label{lem:ineq}
    For $1\le i,j,k\le n$ we have
    \begin{align}
        c_{ii}+c_{jj}&\le c_{ij}+c_{ji}+2\min(r,\lambda_{ij}),\label{eq:pair}\\
        c_{ij}+c_{ik}&\ge\lambda_{jk},\label{eq:tri}\\
        \sum_{j=1}^nc_{ij}&\le nU_n,\qquad U_n=\frac{2r+2n\tau}{cn}.\label{eq:av}
    \end{align}
\end{lemma}

\begin{proof}
    The triangle inequality gives \eqref{eq:tri}, and it gives $c_{ii}\le c_{ij}+\lambda_{ij}$ and $c_{jj}\le c_{ji}+\lambda_{ij}$, hence \eqref{eq:pair} with $\lambda_{ij}$ in place of the minimum.
    Adding \eqref{eq:avx} and \eqref{eq:avy} gives \eqref{eq:av}.
    It remains to prove \eqref{eq:pair} with $r$ in place of the minimum, as in \cite[Section 5.4]{PoRy2026}.
    Let $p\le q$ be the elements $s_i,s_j$ in increasing order.
    For $a\in\F$ put $u_a=(a\meet q)\join p$ and $m(a)=\ell[p,u_a]=\ell[a\meet p,a\meet q]$.
    Computing ranks in an interval of finite length we find
    $$
        \delta(a,p)-\delta(a,q)=2m(a)-\ell[p,q].
    $$
    The middle layer of the chain $q\ge p$ in \eqref{eq:layers} gives
    $$
        m(a)-m(b)\le d(u_a,u_b)\le d(a,b)\le r\qquad (a,b\in\F).
    $$
    Applying this in both directions gives
    $$
        c_{ii}+c_{jj}-c_{ij}-c_{ji}\le2\,|m(a_i)-m(a_j)|\le2r .
    $$
    This completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:upper}]
    Let $n=27N$ with $N\ge1$.
    We call the indices in
    $$
        K=\{N+1,\dots,26N\}
    $$
    central.
    There are $25N$ of them.
    Let $\Lambda=\ell[s_{26N},s_{N+1}]$ be the length of the central part of the chain.
    We sum \eqref{eq:pair} over all ordered pairs $(i,j)\in K^2$, using $\lambda_{ij}$ if $|i-j|<5N$ and $r$ otherwise.
    Since $c_{ii}\ge M$, the left-hand side is at least $2(25N)^2M$, so
    \begin{equation}\label{eq:sum}
        1250N^2M\le2\sum_{i,j\in K}c_{ij}+2\sum_{\substack{i,j\in K\\|i-j|<5N}}\lambda_{ij}
        +2r\,\bigl|\{(i,j)\in K^2:|i-j|\ge5N\}\bigr| .
    \end{equation}

    \emph{Distances to the ends.}
    Let $i\in K$.
    For $1\le j\le N$ the interval $[s_{26N+j},s_j]$ contains the central part of the chain, so $c_{ij}+c_{i,26N+j}\ge\Lambda$ by \eqref{eq:tri}.
    Together with \eqref{eq:av} this gives
    $$
        \sum_{j\in K}c_{ij}\le27N\,U_n-N\Lambda .
    $$

    \emph{Close pairs.}
    For $1\le e<5N$ write $\lambda_{i,i+e}=\sum_{k=i}^{i+e-1}\ell[s_{k+1},s_k]$.
    As $i$ ranges over the indices with $i,i+e\in K$, each index $k$ occurs at most $e$ times.
    Hence
    $$
        \sum_{\substack{i,j\in K\\|i-j|<5N}}\lambda_{ij}\le2\sum_{e=1}^{5N-1}e\Lambda=5N(5N-1)\Lambda\le25N^2\Lambda .
    $$

    \emph{Distant pairs.}
    Their number is $2\sum_{e=5N}^{25N-1}(25N-e)=20N(20N+1)$.

    We insert the three estimates into \eqref{eq:sum}.
    The first one contributes $-2\cdot25N\cdot N\Lambda=-50N^2\Lambda$ and the second one at most $50N^2\Lambda$.
    The terms with $\Lambda$ cancel and we obtain
    $$
        1250N^2M\le1350N^2U_n+40N(20N+1)\,r .
    $$
    As $N\to\infty$ we have $U_n\to2r$.
    The number $M$ does not depend on $N$, so
    $$
        M\le\frac{27}{25}\cdot2r+\frac{16}{25}\,r=\frac{14}{5}\,r .
    $$
    Since $M$ is an integer attained by some $w\in\LL^H$, the theorem follows.
\end{proof}

\begin{remark}
    If the central part has relative length $\kappa$ and pairs at relative distance at least $q\kappa$ are treated as distant, then the terms with $\Lambda$ cancel for $1/\kappa=1+2q^2$, and the same computation gives the constant $2/\kappa+(1-q)^2=3-2q+5q^2$.
    Its minimum is $14/5$, for $q=1/5$ and $\kappa=25/27$.
\end{remark}

For a small number of orbits another averaging is better.

\begin{proposition}\label{prop:orbits}
    If $\F$ consists of $m$ orbits of $H$, then there is $w\in\LL^H$ with $\delta(a,w)\le\lfloor(3-1/m)r\rfloor$ for all $a\in\F$.
\end{proposition}

\begin{proof}
    The numbers $\delta(a,s_j)$ depend only on the orbit of $a$, so we can choose each $a_i$ from a fixed set of $m$ representatives.
    If $a_i=a_j$, then $c_{ii}+c_{jj}=c_{ji}+c_{ij}$.
    This happens for at least $n^2/m$ ordered pairs $(i,j)$.
    Summing \eqref{eq:pair} over all ordered pairs with the bound $r$, and using \eqref{eq:av}, we get $2n^2M\le2n^2U_n+2n^2(1-1/m)r$, and it remains to let $n\to\infty$.
\end{proof}

The coefficient is smaller than $14/5$ for $m\le4$.

\subsection{A limitation of the numerical inequalities}\label{sec:limit}
We record precisely which information about a finite chain we retain.
List its distinct values as $z_0>z_1>\dots>z_k$ and let $T_i$ be the fraction of the $n$ terms strictly above $z_i$ for $1\le i\le k$.
Thus $z_j$ occurs with frequency $T_{j+1}-T_j$, where $T_0=0$ and $T_{k+1}=1$.
A member $a\in\F$ determines the numbers
$$
    A_0=d(a,z_0),\quad A_i=\ell[a\meet z_i,a\meet z_{i-1}]\ (1\le i\le k),\quad B=d(z_k,a),
$$
with $0\le A_i\le L_i=\ell[z_i,z_{i-1}]$, and
\begin{equation}\label{eq:Dj}
    \delta(a,z_j)=A_0+\sum_{i=1}^j A_i+\sum_{i=j+1}^k(L_i-A_i)+B .
\end{equation}
The first two terms give $d(a,z_j)$ and the last two give $d(z_j,a)$.
For the profiles of $a,a'\in\F$, writing $u_+=\max(u,0)$ and $R_n=(r+n\tau)/(cn)$, we have
\begin{equation}\label{eq:relax}
    \begin{gathered}
        A_0+\sum_{i=1}^k(1-T_i)A_i\le R_n,\qquad B+\sum_{i=1}^k T_i(L_i-A_i)\le R_n,\\
        (A_0-A_0')_++\sum_{i=1}^k(A_i-A_i')_++(B'-B)_+\le r .
    \end{gathered}
\end{equation}
Indeed, the first two left-hand sides are the averages of the two directed distances, so Lemma \ref{lem:average} gives the first line.
For the second, apply \eqref{eq:layers} to the chain of distinct values.
In each layer the directed distance dominates the positive part of the rank difference.
At the top the difference is $A_0-A_0'$, and at the bottom it is $B'-B$ since $B$ measures the distance down from $z_k$.

Conversely, the numerical profiles alone give \eqref{eq:pair}--\eqref{eq:av}.
For $j<l$ the distance along the chain is $\sum_{j<i\le l}L_i$.
The costs in \eqref{eq:Dj} at $j$ and $l$ sum to at least this distance and differ by at most this distance.
For two profiles the difference of these differences is, up to sign, $2\sum_{j<i\le l}(A_i-A_i')$, bounded in absolute value by $2r$ by the second line of \eqref{eq:relax}.
Finally, the first line gives the average bound $2R_n=U_n$.

\begin{proposition}\label{prop:limit}
    For $r=18$ and every $n\ge20$ there are eight numerical profiles on a chain of $n$ terms with eight distinct levels satisfying \eqref{eq:relax} for all ordered pairs.
    At each level the maximum cost in \eqref{eq:Dj} is $50=(25/9)r$.
\end{proposition}

\begin{proof}
    Take the data in Table \ref{tab:limit}.
    At the displayed frequencies both averages are $18$ in each row.
    For rows $j,l$ the left-hand side of the second line of \eqref{eq:relax} is zero on the diagonal, $L_{\max(j,l)}$ for adjacent rows and $18$ otherwise.
    The cost of row $j$ at level $l$ is $50$ if $j=l$, $50-L_{\max(j,l)}$ if $|j-l|=1$, and $32$ otherwise.

    For $n$ divisible by $20$ the frequencies are realized by repeating the levels in proportions $4:1:3:2:2:3:1:4$.
    In general round each $nT_i$ to the nearest integer, breaking ties upwards, and divide by $n$.
    The rounded fractions remain strictly ordered since consecutive $T_i$ differ by at least $1/20$.
    Only the two averages change, each by at most $\sum_i L_i/(2n)=32/n$, whereas $R_n\ge18(n+1)/(n-1)>18+32/n$.
\end{proof}

\begin{table}[ht]
    \centering
    \small
    \begin{tabular}{c|c|ccccccc|c}
        $i$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & \\
        $T_i$ & & $1/5$ & $1/4$ & $2/5$ & $1/2$ & $3/5$ & $3/4$ & $4/5$ & \\
        $L_i$ & & $10$ & $8$ & $10$ & $8$ & $10$ & $8$ & $10$ & \\
        \hline
        $j$ & $A_0$ & $A_1$ & $A_2$ & $A_3$ & $A_4$ & $A_5$ & $A_6$ & $A_7$ & $B$ \\
        \hline
        $0$ & $9$ & $0$ & $0$ & $5$ & $4$ & $5$ & $4$ & $5$ & $0$ \\
        $1$ & $4$ & $10$ & $0$ & $0$ & $4$ & $5$ & $4$ & $5$ & $0$ \\
        $2$ & $0$ & $10$ & $8$ & $0$ & $0$ & $5$ & $4$ & $5$ & $0$ \\
        $3$ & $0$ & $5$ & $8$ & $10$ & $0$ & $0$ & $4$ & $5$ & $0$ \\
        $4$ & $0$ & $5$ & $4$ & $10$ & $8$ & $0$ & $0$ & $5$ & $0$ \\
        $5$ & $0$ & $5$ & $4$ & $5$ & $8$ & $10$ & $0$ & $0$ & $0$ \\
        $6$ & $0$ & $5$ & $4$ & $5$ & $4$ & $10$ & $8$ & $0$ & $4$ \\
        $7$ & $0$ & $5$ & $4$ & $5$ & $4$ & $5$ & $8$ & $10$ & $9$ \\
    \end{tabular}
    \caption{Numerical profiles for Proposition \ref{prop:limit}, with $r=18$.}
    \label{tab:limit}
\end{table}

Thus \eqref{eq:Dj} and \eqref{eq:relax} alone cannot guarantee a level with maximum cost below $(25/9)r$.
Realizability of the profiles by a family in a modular lattice would be a separate issue.
The table gives no lower bound on $\Cinv$.

\section{Boolean lattices}\label{sec:lower}

In this section we prove Theorems \ref{thm:lower} and \ref{thm:boolean}.
The construction generalizes the one in \cite[Theorem 6.4]{PoRy2026}.
We first approximate prescribed densities by sets with simultaneous upper bounds on all translated differences.

\begin{lemma}\label{lem:random}
    Let $S\subset[0,1]$ be a finite set of rational numbers and let $\varepsilon>0$.
    For all large $e$ there are subsets $T_p$, $p\in S$, of the group $\Omega=\mathbb F_2^e$ such that for all $p,p'\in S$ and $h\in\Omega$
    $$
        \bigl||T_p|-p|\Omega|\bigr|\le\varepsilon|\Omega|,\qquad
        |T_p\setminus(T_{p'}+h)|\le\bigl(p(1-p')+\varepsilon\bigr)|\Omega| .
    $$
\end{lemma}

\begin{proof}
    Let $q$ be a common denominator of the elements of $S$.
    Give the points of $\Omega$ independent uniform labels in $\{1,\dots,q\}$, and let $T_p$ be the set of points with label at most $pq$.
    Put $Q=|\Omega|$.
    The size of $T_p$ is a sum of $Q$ independent variables in $[0,1]$ with total mean $pQ$.
    If $h\ne0$, then $\Omega$ is a union of $Q/2$ disjoint pairs $\{z,z+h\}$, and $|T_p\setminus(T_{p'}+h)|$ is a sum of $Q/2$ independent contributions of these pairs, with values in $[0,2]$ and total mean $p(1-p')Q$.
    If $h=0$, it is a sum of $Q$ independent variables in $[0,1]$ with total mean $\max(p-p',0)Q\le p(1-p')Q$.
    By Hoeffding's inequality each required estimate fails with probability at most $2\exp(-\varepsilon^2Q)$.
    There are $O(Q)$ estimates, so for large $Q$ all of them hold with positive probability.
\end{proof}

\begin{proposition}\label{prop:realize}
    Let $m_1,\dots,m_b$ be positive integers, let $P=(p_{ki})$ be a $K\times b$ matrix of rational numbers in $[0,1]$ with $\max D(k,l)>0$, and let $\eta>0$.
    For arbitrarily large integers $r$ there are a finite set $X$, a group $G$ of permutations of $X$ and a $G$-invariant family $\F$ of subsets of $X$ with $0<r(\F)\le r$ such that every $G$-invariant set $w\subset X$ satisfies
    $$
        \max_{a\in\F}|a\mathbin{\triangle}w|\ge(\val(m,P)-\eta)\,r .
    $$
\end{proposition}

\begin{proof}
    Write $D_*=\max_{k,l}D(k,l)$ and $C_*=\min_J\max_k\cost(k,J)$.
    We have $C_*>0$, since zero cost for all rows at one $J$ would make every row the indicator of $J$ and give $D_*=0$.
    Put $\sigma=\sum_i m_i$ and choose $\varepsilon>0$ so small that
    $$
        C_*>\varepsilon\sigma,\qquad
        \frac{C_*-\varepsilon\sigma}{D_*+\varepsilon\sigma}>\val(m,P)-\eta .
    $$
    Take $\Omega$ and $T_p$ from Lemma \ref{lem:random} for the set of all $p_{ki}$ and put $Q=|\Omega|$.
    Let $X$ be the disjoint union of the blocks $X_i=\{i\}\times\Omega\times\{1,\dots,m_i\}$.
    For $1\le k\le K$ and $h=(h_1,\dots,h_b)\in\Omega^b$ let
    $$
        a_{k,h}=\bigcup_{i=1}^b\{i\}\times(T_{p_{ki}}+h_i)\times\{1,\dots,m_i\},
    $$
    and let $\F$ be the family of all $a_{k,h}$.
    Let $G$ be generated by the independent translations of the blocks and by the permutations of the copies of $\Omega$ inside each block.
    It preserves $\F$ and is transitive on each $X_i$.
    By Lemma \ref{lem:random}
    $$
        |a_{k,h}\setminus a_{l,h'}|\le(D_*+\varepsilon\sigma)Q ,
    $$
    and we let $r$ be the integer part of the right-hand side, which tends to infinity with $Q$.
    A $G$-invariant set is a union $w$ of the blocks $X_i$ with $i\in J$, for some $J$, and
    $$
        |a_{k,h}\mathbin{\triangle}w|\ge(\cost(k,J)-\varepsilon\sigma)\,Q .
    $$
    Maximizing over $k$ gives a distance of at least $(C_*-\varepsilon\sigma)Q$, which proves the desired bound.
    This distance is positive, so $\F$ cannot consist of just one set, which would itself be $G$-invariant.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:boolean}, the equality]
    Let $\F$ be a family of subsets of a finite set $\Omega$ with $r=r(\F)>0$.
    Let $X_1,\dots,X_b$ be the orbits of $H$ on $\Omega$ and let $\F_1,\dots,\F_K$ be the orbits of $H$ on $\F$.
    Put $m_i=|X_i|$ and $p_{ki}=|a\cap X_i|/m_i$ for $a\in\F_k$, which does not depend on the choice of $a$.
    The $H$-invariant sets are the unions of the $X_i$, so
    $$
        \min_w\max_{a\in\F}|a\mathbin{\triangle}w|=\min_J\max_k\cost(k,J).
    $$
    Let $a\in\F_k$ and $b\in\F_l$.
    For a uniformly random $h\in H$ and $x\in X_i$, the probability that $x\in hb$ is $p_{li}$.
    Hence
    $$
        r\ge\frac1{|H|}\sum_{h\in H}|a\setminus hb|=\sum_i|a\cap X_i|\,(1-p_{li})=D(k,l).
    $$
    If $\max D(k,l)>0$, the ratio in the theorem is at most $\val(m,P)\le\beta$.
    If all $D(k,l)$ vanish, then $D(k,k)=0$ shows that all $p_{ki}$ are $0$ or $1$, and then $D(k,l)=D(l,k)=0$ shows that all rows of $P$ are equal.
    In this case $\F$ consists of one invariant set, which contradicts $r>0$.

    For the converse inequality note that $\val$ is continuous in $m$ and $P$ and does not change when $m$ is multiplied by a constant.
    So $\beta$ is also the supremum over integral $m$ and rational $P$.
    In Proposition \ref{prop:realize} the full group $H$ of the family contains $G$.
    Every $H$-invariant set is therefore $G$-invariant.
    Since $0<r(\F)\le r$, division by $r(\F)$ gives a ratio at least $\val(m,P)-\eta$ for the constructed family.
    Letting $\eta$ tend to zero and taking the supremum proves the reverse inequality.
\end{proof}

Theorem \ref{thm:upper} applies to the lattice of subsets of $\Omega$, whose automorphisms are the permutations of $\Omega$.
Hence $\beta\le\Cinv\le14/5$.

\subsection{Explicit data}
We begin with an example that can be checked by hand.
Let $m=(2,7,7,2)$ and $p_{ki}=\frac12(1+V_{ki}/m_i)$, where
$$
    V=\begin{pmatrix}
        0&3&-1&-2\\
        2&-2&2&-2\\
        2&1&-3&0
    \end{pmatrix}.
$$
The rows of $V$ have sum zero, and $\cost(k,J)=9-\sum_{i\in J}V_{ki}$.
For every $J$ at least one of these three sums is nonpositive.
Indeed, for singletons and for pairs containing the first column the minimum is nonpositive and the maximum nonnegative, and taking complements reverses the signs.
Thus
$$
    \min_J\max_k\cost(k,J)\ge9 .
$$
Moreover,
$$
    D(k,l)=\frac14\Bigl(18-\sum_i\frac{V_{ki}V_{li}}{m_i}\Bigr)\le\frac14\Bigl(18-\frac67\Bigr)=\frac{30}7 ,
$$
because the numbers $\sum_iV_{ki}V_{li}/m_i$ are $24/7$, $36/7$, $24/7$ for $k=l$ and $6/7$ for $k\ne l$.
Hence $\beta\ge9\cdot7/30=21/10$ already with three rows.
The corresponding families in Proposition \ref{prop:realize} have at most three orbits, even under the full stabilizer.

We found larger tables by local numerical optimization and rounded the results.

\begin{proposition}\label{prop:table}
    For the weights and densities in Table \ref{tab:lower} we have
    $$
        \val(m,P)=\frac{34705475}{14958299}=2.32014\ldots
    $$
\end{proposition}

\begin{proof}
    Evaluating the $64$ ordered pairs and the $256$ choices of $J$ gives
    $$
        \begin{aligned}
            10^6\max_{k,l}D(k,l)&=10^6D(1,6)=598331960,\\
            10^3\min_J\max_k\cost(k,J)&=10^3\cost(3,\{7,8\})=1388219.
        \end{aligned}
    $$
    The program in the appendix verifies these extrema using integers.
\end{proof}

\begin{table}[ht]
    \centering
    \small
    \begin{tabular}{c|rrrrrrrr}
        $m_i$ & $460$ & $450$ & $375$ & $326$ & $307$ & $307$ & $257$ & $151$ \\
        \hline
        $k=1$ & $383$ & $500$ & $500$ & $0$ & $0$ & $1000$ & $770$ & $1000$ \\
        $2$ & $115$ & $1000$ & $500$ & $645$ & $0$ & $113$ & $615$ & $1000$ \\
        $3$ & $731$ & $482$ & $1000$ & $290$ & $0$ & $292$ & $0$ & $875$ \\
        $4$ & $359$ & $0$ & $685$ & $986$ & $0$ & $484$ & $784$ & $1000$ \\
        $5$ & $501$ & $354$ & $692$ & $104$ & $500$ & $0$ & $1000$ & $1000$ \\
        $6$ & $603$ & $518$ & $717$ & $359$ & $0$ & $286$ & $1000$ & $22$ \\
        $7$ & $1000$ & $500$ & $0$ & $500$ & $0$ & $251$ & $656$ & $1000$ \\
        $8$ & $621$ & $509$ & $766$ & $320$ & $0$ & $241$ & $1000$ & $1000$ \\
    \end{tabular}
    \caption{Weights $m_i$ and densities $1000\,p_{ki}$ for Proposition \ref{prop:table}.}
    \label{tab:lower}
\end{table}

This completes the proof of Theorem \ref{thm:boolean}.

\subsection{Passage to subspaces}
We use the sign changes of \cite[Theorem 6.4]{PoRy2026} and, in characteristic two, the two-dimensional blocks used by Ryan for a one-sided lower bound \cite[README.md, characteristic two]{Ryan2026AlmostInvariant}.
Here both distances scale by the block dimension, so the ratio is unchanged.

\begin{proof}[Proof of Theorem \ref{thm:lower}]
    Take $X$, $G_0$, $\F_0$ and $r_0$ from Proposition \ref{prop:realize} for Table \ref{tab:lower} with $0<\eta<\val(m,P)-2.32$.
    Put $s=1$ if $\operatorname{char}D\ne2$ and $s=2$ otherwise.
    For $a\subset X$ put
    $$
        V_a=\bigoplus_{x\in a} U_x\subset V=\bigoplus_{x\in X}U_x,
        \qquad U_x=D^s
    $$
    with scalars acting on the right.
    Let $G_0$ permute the summands, using their standard bases.
    On each $U_x$ independently let $K_x=\{1,-1\}$ act by signs if $s=1$, and let $K_x=\mathrm{GL}_2(\mathbb F_2)$ act by left multiplication if $s=2$.
    In the latter case the entries lie in the prime field of $D$.
    The finite group $G=(\prod_x K_x)\rtimes G_0$ preserves $\F=\{V_a:a\in\F_0\}$.

    Suppose $W$ is $G$-invariant and some $v\in W$ has nonzero component in $U_x$.
    If $s=1$, subtracting $v$ from its image under the sign change at $x$ gives a nonzero vector supported on $x$, so $U_x\subset W$.
    If $s=2$, write the component as $(u_1,u_2)$ and choose $i$ with $u_i\ne0$.
    Add coordinate $i$ to the other coordinate in $U_x$, leaving all other summands fixed.
    Subtracting $v$ gives a vector in $W$ supported on a single coordinate with value $u_i$.
    Right multiplication by $u_i^{-1}$ and interchange of the two coordinates give both basis vectors.
    Thus $W=V_w$, where $w$ is the union of the supports of the vectors in $W$ and is $G_0$-invariant.

    Set $r=sr_0$.
    Then $d(V_a,V_b)=s|a\setminus b|\le r$ for $a,b\in\F_0$, while for some $a\in\F_0$
    $$
        \delta(V_a,W)=s|a\mathbin{\triangle}w|\ge(\val(m,P)-\eta)r>2.32\,r.
    $$
    Every element fixed by the full stabilizer of $\F$ is in particular $G$-invariant.
\end{proof}

\section{Questions}

\begin{question}
    Is $\Cinv=\beta$?
    In other words, are Boolean lattices extremal?
\end{question}

For finite Boolean lattices the group average of $|a\setminus hb|$ is determined by densities.
The proof uses the decomposition of invariant sets into orbits of points.
For general linear actions the invariant subspaces need not form a Boolean lattice.

\begin{question}
    What is the value of $\beta$, and is it attained for some finite $K$ and $b$?
\end{question}

\begin{question}
    What are the best constants for families with exactly two orbits?
\end{question}

Proposition \ref{prop:orbits} gives the upper bound $5/2$.

\appendix
\section{Verification of Table \ref{tab:lower}}

The following Python program uses only integers and the standard library.
It prints the numerator and the denominator of $\val(m,P)$ and checks that the quotient exceeds $2.32$.

\begin{small}
\begin{verbatim}
from fractions import Fraction
m = [460, 450, 375, 326, 307, 307, 257, 151]
P = [[ 383,  500,  500,   0,   0, 1000,  770, 1000],
     [ 115, 1000,  500, 645,   0,  113,  615, 1000],
     [ 731,  482, 1000, 290,   0,  292,    0,  875],
     [ 359,    0,  685, 986,   0,  484,  784, 1000],
     [ 501,  354,  692, 104, 500,    0, 1000, 1000],
     [ 603,  518,  717, 359,   0,  286, 1000,   22],
     [1000,  500,    0, 500,   0,  251,  656, 1000],
     [ 621,  509,  766, 320,   0,  241, 1000, 1000]]
D = max(sum(w*x*(1000-y) for w, x, y in zip(m, p, q))
        for p in P for q in P)
def cost(p, J):
    return sum(w*(1000-x if J >> i & 1 else x)
               for i, (w, x) in enumerate(zip(m, p)))
N = min(max(cost(p, J) for p in P) for J in range(256))
assert D == 598331960 and N == 1388219
assert D == sum(w*x*(1000-y)
                for w, x, y in zip(m, P[0], P[5]))
assert N == cost(P[2], (1 << 6) | (1 << 7))
v = Fraction(1000*N, D)
print(v.numerator, v.denominator)
assert v == Fraction(34705475, 14958299)
assert v > Fraction(232, 100)
\end{verbatim}
\end{small}


\begin{thebibliography}{9}

\bibitem{BeLe1989}
    G.~M.~Bergman and H.~W.~Lenstra, Jr., {\it Subgroups close to normal subgroups}, J. Algebra {\bf 127} (1989), 80--97.

\bibitem{BrPaPr1995}
    L.~Brailovsky, D.~V.~Pasechnik and C.~E.~Praeger, {\it Subsets close to invariant subsets for group actions}, Proc. Amer. Math. Soc. {\bf 123} (1995), 2283--2295.

\bibitem{ChChHiOs2020}
    J.~Chalopin, V.~Chepoi, H.~Hirai and D.~Osajda, {\it Weakly modular graphs and nonpositive curvature}, Mem. Amer. Math. Soc. {\bf 268} (2020), no.~1309.

\bibitem{Hu2026}
    A.~Hu (contributor), {\it The quadratic one-sided bound for arbitrary invariant subspace families}, \href{https://hexagonmath.org/2612.08431v1}{Hexagon 2612.08431v1}, December 26, 2026.

\bibitem{KaPo2023}
    D.~Kazhdan and A.~Polishchuk, {\it Almost invariant subspaces and operators}, Pure Appl. Math. Q. {\bf 19} (2023), 1975--1983, arXiv:2107.08085.

\bibitem{Ne1996}
    P.~M.~Neumann, {\it Permutation groups and close-knit families of sets}, Arch. Math. (Basel) {\bf 67} (1996), 265--274.

\bibitem{PoRy2026}
    A.~Polishchuk and J.~Ryan, {\it Almost invariant elements in modular lattices and subspaces}, \href{https://arxiv.org/abs/2612.00906v1}{arXiv:2612.00906v1}, December 1, 2026.

\bibitem{Ryan2026AlmostInvariant}
    J.~Ryan, {\it Almost invariant subspaces are close to invariant subspaces, in Lean 4}, repository documentation, \href{https://github.com/jackryan225/almost-invariant-subspaces/tree/0c127b8328bbb5cf8d46bcf3610044418b0bdf51}{revision \texttt{0c127b8328}}, 2026, \url{https://github.com/jackryan225/almost-invariant-subspaces}.

\bibitem{Wa1998}
    F.~O.~Wagner, {\it Almost invariant families}, Bull. London Math. Soc. {\bf 30} (1998), 235--240.

\end{thebibliography}
\end{document}